\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Nonexistence of perfect two-error-correcting codes when the alphabet size has exactly two prime divisors},
  pdfauthor={Yiheng Fang}
}
\providecommand{\the@dateline}{}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Z}{\mathbb Z}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{plain}
\newtheorem{corollary}[theorem]{Corollary}

\title{Nonexistence of perfect two-error-correcting codes\\
when the alphabet size has exactly two prime divisors}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Perfect two-error-correcting codes partition a Hamming space into balls
of radius two. We prove that no such partition with at least two centers
exists when the alphabet size has exactly two distinct prime divisors,
for any positive exponents and any word length. The classical Hamming
eigenspace projectors force every prime in the gap between the two Lloyd
roots to divide the alphabet size. The root identities then rule out all
two-prime cases, including the shared factors that can arise at two and
three. For alphabet sizes with exactly three prime divisors, all greater
than three, we give an equivalent prime-power formulation of the
arithmetic conditions. We exclude subclasses whose two smallest prime
divisors are at most \(500\) or whose prime divisors meet an explicit
pairwise proximity bound. We also derive a
coordinate-slice formula whose coefficients are integral for arbitrary
integer initial tables whenever the packing and root conditions hold
and the gap is supported on the alphabet primes.
\end{abstract}

\vspace{4pt}

\section{Introduction}\label{sec:intro}

Let \(\Sigma\) be an alphabet of size \(q\). A perfect two-error-correcting
code is a set \(C\subseteq\Sigma^n\) such that every word is within
Hamming distance two of exactly one word of \(C\). Thus a perfect code
is both a packing and a covering by the same Hamming balls. The
classification problem asks when this simultaneous equality can occur.
We call a code nontrivial if it has at least two codewords. Two radius-two
balls with centers at distance at most four intersect, by distributing
the differing coordinates between the two centers. Hence every
nontrivial code has \(n\ge5\).

The classification of perfect codes correcting multiple errors over
prime-power alphabets leaves only the Golay parameters and the binary
repetition cases among codes with at least two centers
\cite{heden}. For alphabets of non-prime-power size, the remaining
multiple-error existence problem is at radius two \cite{bennett}.
We settle it for alphabet sizes with two prime divisors.

\begin{theorem}\label{thm:two}
Let \(p\) and \(t\) be distinct primes, and let \(h,\ell\ge1\).
For every alphabet \(\Sigma\) of size \(q=p^h t^\ell\) and every
\(n\ge5\), there is no perfect two-error-correcting code in
\(\Sigma^n\).
\end{theorem}

Bassalygo, Zinov'ev, Leont'ev and Fel'dman excluded
\(q=2^h3^\ell\) \cite[reference~3]{bennett} (\href{https://www.mathnet.ru/eng/ppi1590}{original article}).
Reuvers proved finiteness for a fixed alphabet size and excluded, in
particular, odd two-prime sizes coprime to six when one prime is
\(1\) modulo the other \cite[Theorems~3.4.3 and~4.3.2]{reuvers}.
Cazorla Garc\'ia obtained exclusions for individual alphabet sizes by
solving families of Diophantine equations \cite[Theorem~1]{cazorla}.
Bennett excluded small greatest prime factors and several ranges for
\(q=2^h p^\ell\), including \(h\le20\) and sufficiently large \(h\)
\cite[Theorems~2--5]{bennett}. Theorem~\ref{thm:two} is uniform in both
prime bases and both exponents.

The proof starts with the classical Hamming eigenspace decomposition
\cite{bcn} and the quadratic Lloyd polynomial. The projectors have
entries in \(\Z[1/q]\). Comparing the first two covering layers
therefore restricts the prime divisors of the difference of the two
Lloyd roots. We combine this restriction with the root sum and
discriminant identities. Prime factors greater than three cannot be
shared by the roots and the gap, and divisibility by two or three is
handled by a separate argument.

If \(q\) has exactly three prime divisors, all exceeding three, the same
identities put the odd root, half the even root, and the gap on three
distinct prime bases. Theorem~\ref{thm:reduction} gives the resulting
arithmetic characterization. Theorem~\ref{thm:exclusions} gives an
explicit bound in terms of any two of the bases, refining the
qualitative finiteness statement of Bennett \cite[Theorem~5]{bennett}
in this setting. It also excludes triples with bounded smallest bases
and triples satisfying a quantitative proximity condition.
Theorem~\ref{thm:length} gives lower bounds for the length and the
exponents of the root powers. Finally, Theorem~\ref{thm:slices}
gives a closed formula for counts after prescribing coordinate symbols.
Krotov's reconstruction already determines the genuine counts from
suitable local data \cite[Section~7]{krotov}. The formula here extends to
every pair of integer initial tables and preserves integrality.

\section{Spectral and arithmetic conditions}\label{sec:spectral}

Write \(\rho\) for Hamming distance and \(A_j\) for the operator that sums
over words at distance \(j\). Let \(S_i\) sum over all \(q\) symbols
in coordinate \(i\), including the current symbol. The commuting
projections \(S_i/q\) and \(\Id-S_i/q\) split the space of functions
on \(\Sigma^n\) into levels \(0,\ldots,n\), with level \(k\) obtained
by grouping products containing \(k\) factors of the second kind.
The matrix entries of every level projector lie in \(\Z[1/q]\).
On a product with \(k\) such factors, \(S_i-\Id\) has eigenvalue
\(-1\) in those \(k\) coordinates and \(q-1\) elsewhere.
Thus \(A_1=\sum_i(S_i-\Id)\) has level-\(k\) eigenvalue
\(L(k)=n(q-1)-qk\). The identity
\(A_2=\sum_{i<j}(S_i-\Id)(S_j-\Id)\) gives the eigenvalue
\(\bigl(L(k)^2-(n-k)(q-1)^2-k\bigr)/2\) for \(A_2\).
With
\begin{equation}\label{eq:volume}
 V=1+n(q-1)+\binom{n}{2}(q-1)^2 ,
\end{equation}
the eigenvalue of \(\Id+A_1+A_2\) is therefore
\begin{equation}\label{eq:lloyd}
 F(k)=V-\frac q2\bigl(2(q-1)(n-2)+3q\bigr)k+\frac{q^2}{2}k^2 .
\end{equation}

\begin{proposition}\label{prop:spectral}
If a perfect two-error-correcting code exists, then \(V\mid q^n\),
\(F\) has distinct integer roots \(1\le r<s\le n\), and
\(d=s-r\) satisfies \(d\mid q^{n-r-1}\).
\end{proposition}

\begin{proof}
The covering equation for \(f=\mathbf{1}_C\) is
\((\Id+A_1+A_2)f=1\), and counting gives \(V|C|=q^n\).
The constant component of \(f\) is \(1/V\), and each nonzero
nonconstant component occurs at a root of \(F\).
Take words \(x_1,x_2\) at distances one and two from a codeword.
By unique coverage, \(f(x_1)=f(x_2)=0\), and \(A_1f\) takes the
values \(1,0\), respectively. A single nonconstant level would
make \(A_1f\) a linear combination of \(1\) and \(f\), giving
equal values at these words. Consequently both roots occur, and
\(f=1/V+g_r+g_s\) with \(g_r,g_s\) in the two levels. Taking the
difference of the adjacency values gives
\begin{equation}\label{eq:projector}
 1=qd\bigl(g_r(x_1)-g_r(x_2)\bigr).
\end{equation}
The projector entries imply that every prime dividing \(d\) divides
\(q\). For each such prime \(p\),
\(v_p(d)\le d-1\le n-r-1\), proving the claimed divisibility.
\end{proof}

For \(q\ge2\) and \(n\ge5\), call \((q,n)\) \emph{admissible} if
\(V\mid q^n\), \(F\) has two roots \(1\le r<s\le n\) in \(\Z\),
and every prime dividing \(d=s-r\) divides \(q\).
The sum, product and discriminant in \eqref{eq:lloyd} give the
classical root identities \cite[Section~2]{bennett}. See also
Reuvers \cite[Lemma~3.2.7]{reuvers}.
\begin{align}
 q(r+s)&=2(q-1)(n-2)+3q, & q^2rs&=2V,\label{eq:vieta}\\
 q(d^2-1)&=2(r+s-3), & q^2(d^2-1)&=4(q-1)(n-2).\label{eq:gap}
\end{align}
In particular \(d\ge2\) and \(q-1\mid d^2-1\). If \(q\) is odd,
the stronger condition \(4(q-1)\mid d^2-1\) holds. Packing and
\eqref{eq:vieta} restrict the prime factors of the roots to those
of \(2q\). For odd \(q\), the volume \(V\) is odd, so one root
is odd and the other has valuation one at two.
A prime \(p>3\) dividing \(q\) can divide at most one of
\(r,s,d\). Indeed, divisibility of any two by \(p\) implies
divisibility of both roots, whereas \eqref{eq:gap} gives
\(r+s\equiv3\pmod p\). For \(q\ge6\),
\begin{equation}\label{eq:ratio}
 4r-8d=q(d^2-1)+6-10d\ge 2d(3d-5)>0,\qquad
 r>2d,\quad \frac sr<\frac32 .
\end{equation}

\section{The two-prime case}\label{sec:two}

\begin{lemma}\label{lem:gap-div}
For an admissible pair with \(q>6\), the gap \(d\) divides neither root.
\end{lemma}

\begin{proof}
If \(d\) divides one root, it divides the other and their sum. For odd
\(q\), the gap is odd, and \eqref{eq:gap} then implies that \(d\)
is a power of three and \(q\equiv6\pmod d\). The length congruence
\(4(q-1)\mid d^2-1\) rules out \(d=3\), so \(d\ge9\).
For even \(q\), \eqref{eq:gap} gives \(q/2\equiv3\pmod d\).
In either case put \(q=6+td\) with \(t\ge1\), where \(t\) is even
if \(q\) is even. The condition \(5+td\mid d^2-1\) gives
\(t<d\) and, upon multiplication by \(t^2\), \(5+td\mid25-t^2\).

If \(q\) is odd, \(t=1\) requires \(5+d\ge14\) to divide \(24\),
giving \(d=19\), which is impossible. For \(2\le t\le4\),
the positive integer \(25-t^2\) is smaller than \(5+td\).
For \(t\ge6\) the same holds for \(t^2-25\) since \(t<d\).
Thus \(t=5\). Now \(s/d=(qd-3)/4\) by \eqref{eq:gap}. Any odd
prime in this integer divides \(q\), since it divides \(s\), and
then divides \(3\). Its valuation at three is one because \(9\mid d\).
Its valuation at two is at most one because \(q\) is odd. This gives
\(s/d\le6\), contrary to \((qd-3)/4>6\).

For even \(q\), the same inequality excludes \(t\ge6\).
If \(t=4\), then \(5+4d\ge13\) cannot divide \(9\).
If \(t=2\), then \(5+2d\ge9\) divides \(21\), giving \(d=8\)
and \(q=22\). Formula \eqref{eq:gap} gives \(r=344=8\cdot43\)
in this case, contrary to the support of the roots.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Suppose \((q,n)\) is admissible, as required by
Proposition~\ref{prop:spectral}. For \(q=6\), \eqref{eq:gap} gives
the roots \(d(3d-1)/2\) and \(d(3d+1)/2\). If \(d\) is even,
\(3d\pm1\) are odd integers greater than one and prime to three.
If \(d\) is odd, \(d\ge3\), and the consecutive integers
\((3d\pm1)/2\) are greater than one and prime to three. In both
cases an odd factor prime to three contradicts the support of the roots.

Assume \(q>6\). If \(q\) is odd and prime to three, the odd root,
half the even root, and \(d\) are odd integers greater than one by
\eqref{eq:ratio}. Their prime supports are disjoint, so there must
be at least three distinct prime divisors of \(q\).

If \(q=3^h p^\ell\) for \(p>3\), the condition \(p\mid d\)
would make the roots \(3^i\) and \(2\cdot3^j\). If \(i\le j\),
their ratio is at least two. If \(i>j\), it is at least \(3/2\).
Both contradict \eqref{eq:ratio}. Thus \(d\) is a power of three.
At least one root avoids \(p\), so it is a power of three or twice
one. Since that root exceeds \(2d\), it is divisible by \(d\),
contrary to Lemma~\ref{lem:gap-div}.

If \(q=2^h p^\ell\) for \(p>3\), the condition \(p\mid d\)
would make both roots powers of two, with ratio at least two.
Thus \(d\) is a power of two. A root avoiding \(p\) is a power of
two greater than \(2d\), again contradicting
Lemma~\ref{lem:gap-div}.

It remains to treat \(q=2^h3^\ell>6\). If \(d\) is odd, it is
a power of three and divides the odd root, a power of three
greater than \(2d\). If \(d\) is even, then \(r+s\) is even.
The equation \(r+s-3=(q/2)(d^2-1)\) forces \(h=1\), so
\(\ell\ge2\) and \(r+s\equiv3\pmod9\).
When \(3\nmid d\), neither root is divisible by three, since
their sum is divisible by three and their difference is prime to
three. This makes both roots powers of two. When \(9\mid d\),
the two roots are congruent modulo nine and both have valuation
one at three, so both are three times powers of two. Each case
violates the ratio bound. In the remaining case \(d=3\cdot2^e\)
with \(e\ge1\), both roots are divisible by three and at least
one has valuation exactly one at three. If either root has
valuation \(j<e\) at two, both do. The root of valuation one at
three would then be \(3\cdot2^j<d\), contradicting
\eqref{eq:ratio}. Both roots are therefore divisible by \(d\),
which Lemma~\ref{lem:gap-div} excludes.
\end{proof}

\section{Three prime divisors}\label{sec:three}

\begin{theorem}\label{thm:reduction}
Suppose \(q\) has exactly three distinct prime divisors, all greater
than three, and \(n\ge5\). Then \((q,n)\) is admissible if and only if
there is an ordering \(P,T,U\) of these primes and positive integers
\(a,b,c\), with \(c>v_U(q)\), satisfying the following conditions.
Put \(R=P^a\), \(B=T^b\), \(d=U^c\), and choose \(E\in\{d,-d\}\)
with \(E\equiv1\pmod4\). Then
\begin{align}
 4(q-1)&\mid d^2-1,&
 n&=2+\frac{q^2(d^2-1)}{4(q-1)},\label{eq:three-length}\\
 4R&=q(d^2-1)+6-2E,&
 8B&=q(d^2-1)+6+2E.\label{eq:three-roots}
\end{align}
The roots are \(R,2B\). Moreover \(a>v_P(q)\) and \(b>v_T(q)\).
If \(o_P,o_T\) are the orders of \(P,T\) modulo \(|E-1|/2\), then
\(a/o_P,b/o_T\in\{1,2,3\}\).
\end{theorem}

\begin{proof}
For admissible parameters, the odd root \(R\), half the even root \(B\),
and \(d\) exceed one by \eqref{eq:ratio}. All three are odd and have
disjoint prime supports. They are therefore powers of distinct primes
\(P,T,U\). Set \(E=2B-R\). Equations \eqref{eq:gap} give
\eqref{eq:three-length} and \eqref{eq:three-roots}, and reducing the
identity for \(8B\) modulo eight gives \(E\equiv1\pmod4\).
Since \(d\ge5\),
\[
 4(r-q)=q(d^2-5)+6-2d>0 .
\]
Thus \(R>q\) and \(B>q/2\), which give \(a>v_P(q)\) and
\(b>v_T(q)\). If \(c\le v_U(q)\), write \(q=jd\) with \(j>1\).
Then \(jd-1\mid d^2-1\) gives \(j\le d\), and multiplication
by \(j^2\) gives \(jd-1\mid j^2-1\). This fails if \(j<d\).
If \(j=d\), the factor \(4\) in \eqref{eq:three-length} gives
a contradiction.

Conversely, the length in \eqref{eq:three-length} is an integer
at least five. The numbers \(R,2B\) are positive and have sum
\(3+q(d^2-1)/2\) and absolute difference \(d\). They are
therefore the roots of \(F\), by \eqref{eq:vieta} and \eqref{eq:gap}.
Their maximum \(s\) satisfies
\[
 n-s=\frac14\left(2+\frac{q(d^2-1)}{q-1}-2d\right)>0 ,
\]
because \(d^2-1>2d\) for \(d\ge5\).
The root product gives \(V=q^2RB\). For a prime \(p\ge5\) and
\(e\ge1\), \(p^e\ge1+e(p-1)\ge e+2\).
Since \(P^a,T^b\le n\), we have \(a,b\le n-2\).
Consequently \(2v_P(q)+a\le n v_P(q)\) and
\(2v_T(q)+b\le n v_T(q)\). Together with \(2v_U(q)\le n v_U(q)\),
this proves \(V\mid q^n\). The gap has support \(\{U\}\).

For the order claim, \eqref{eq:three-length} gives
\(q\le(d^2+3)/4\). Therefore
\begin{equation}\label{eq:root-size}
 \max(R,2B)\le
 \frac{(d^2+3)(d^2-1)+24+8d}{16}
 <\left(\frac{d+1}{2}\right)^4<d^4 ,
\end{equation}
where the middle numerator difference is
\(4(d^3+d^2-d-5)>0\). Also
\[
 4(R-1)=(E-1)\bigl(q(E+1)-2\bigr),\qquad
 8(B-1)=(E-1)\bigl(q(E+1)+2\bigr).
\]
The factors in parentheses are multiples of four, so
\(M=|E-1|/2\ge2\) divides both \(R-1\) and \(B-1\).
The orders exist and divide \(a,b\), respectively. Since
\(P^{o_P},T^{o_T}\ge M+1\ge(d+1)/2\), \eqref{eq:root-size}
gives \(a/o_P,b/o_T<4\).
\end{proof}

\section{Two prescribed prime divisors}\label{sec:bounds}

For a positive integer \(m\), put
\(\ell(m)=1+\lfloor\log_2 m\rfloor\).
For primes \(u<v\) define
\[
 K(u,v)=2^{38}\ell(u)\ell(v),\qquad X(u,v)=32K(u,v)\ell(K(u,v)).
\]

\begin{theorem}\label{thm:exclusions}
Suppose \(q\) has exactly three distinct prime divisors, all greater than
three. If \((q,n)\) is admissible, then for every pair \(u<v\) of
prime divisors of \(q\),
\[
 \log d<X(u,v),\qquad q<d^2,\qquad n<2+d^4 .
\]
There is no perfect two-error-correcting code if either of the following
conditions holds.
\begin{enumerate}
\item The two smallest prime divisors of \(q\) are at most \(500\).
\item Every pair \(u<v\) of prime divisors of \(q\) satisfies
\begin{equation}\label{eq:close}
 24X(u,v)(v-u)\le(\ell(u)-1)u .
\end{equation}
\end{enumerate}
Infinitely many triples satisfy \eqref{eq:close} for all three pairs,
with their least prime unbounded.
\end{theorem}

\begin{proof}
Write \(q=P^\alpha T^\beta U^\gamma\) as in
Theorem~\ref{thm:reduction}. Put \(x=\log d\) and \(W=qd^2\).
We have \(q\ge385\), \(d\ge5\), and \(q\le(d^2+3)/4<d^2\).
For \(Z=4R,8B\), the respective root identities give
\begin{equation}\label{eq:root-error}
 \left|\frac ZW-1\right|
 \le \delta:=\frac{q+2d+6}{qd^2}<\frac1{2d}.
\end{equation}
For the last inequality, \(d\delta\le1/5+(2+6/5)/385<1/2\).
Integrating \(1/(1+t)\) gives \(|\log(1+y)|\le2|y|\) for
\(|y|\le1/2\). It follows that
\[
 |\log(4R/W)|,\ |\log(8B/W)|<1/d,\qquad
 |\log(2B/R)|<2/d .
\]
From \eqref{eq:root-size} and \(q<d^2\), we have
\(x>1\), \(a,b<4x\), \(\alpha,\beta,\gamma<2x\), and \(c<x\).

For each pair of retained primes, form an expression \(\Lambda\) by
eliminating the remaining prime. The following equalities display the
cancellation.
\begin{align*}
 a\log(8B/W)+\alpha\log(R/(2B))
 &= (3a-\alpha)\log2+[b(a-\alpha)-a\beta]\log T\\
 &\quad-a(\gamma+2c)\log U,\\
 b\log(4R/W)+\beta\log(2B/R)
 &= (2b+\beta)\log2+[a(b-\beta)-b\alpha]\log P\\
 &\quad-b(\gamma+2c)\log U,\\
 \log(2B/R)&=\log2-a\log P+b\log T .
\end{align*}
Each form is nonzero by unique factorization, since the coefficient of
\(\log2\) is positive and the other bases are odd primes. The coefficient
bounds above and \(a>\alpha,\ b>\beta\) give a maximum absolute
coefficient of at most \(16x^2\). In particular the two quantities
subtracted in each bracket are nonnegative and less than \(16x^2\).
The bounds for the logarithms on the left give
\begin{equation}\label{eq:small-form}
 0<|\Lambda|<12xe^{-x}.
\end{equation}

Use Matveev's bound \cite[Corollary~2.3]{matveev} over \(\mathbb Q\)
with the three positive bases \(2,u,v\), real logarithms, and heights
\(A_j=\log p_j\) for \(p_j=2,u,v\). Each height exceeds \(0.16\).
In that corollary \(D=\varkappa=1\) and \(B^*\) is the maximum
absolute coefficient. The constant \(C_1(3,1)\) is at most
\((3e/2)30^6 3^{7/2}<243\cdot30^6<2^{38}\).
As \(2^{38}\log 2\log u\log v<K(u,v)\), \eqref{eq:small-form} implies
\begin{equation}\label{eq:matveev}
 x<\log(12x)+K(u,v)\bigl(1+\log(16x^2)\bigr).
\end{equation}
Let \(K=K(u,v)\), \(L=\ell(K)\) and \(X=32KL\).
Then \(\log X<4+2L\), so the right side at \(x=X\) is less than
\(7+2L+K(12+4L)<32KL\). The derivative of \(x\) minus the right
side of \eqref{eq:matveev} is \(1-(1+2K)/x>0\) for \(x\ge X\).
This proves \(x<X\). Equation \eqref{eq:three-length} and
\(q^2/(4(q-1))<q<d^2\) give \(n<2+d^4\).

For the first exclusion, Appendix~\ref{app:certificate} sharpens the
bound to \(\log d<104\) for every pair of primes in \([5,500]\).
It then excludes all six ways to assign the two retained primes to
the root and gap roles, by testing exact integer quotients.

For the second exclusion, take \(u<v\) to be \(P,T\) in increasing
order. By \eqref{eq:root-size}, \(b<4X(u,v)/\log u\), and
\[
 |\log(2B/R)|\ge
 |\log 2+(b-a)\log P|-b|\log(T/P)|.
\]
The first term is at least \(\log2\) because \(P\ge5\).
Using \(\log u>(2/3)(\ell(u)-1)\) and
\(|\log(T/P)|\le(v-u)/u\), condition \eqref{eq:close} makes the
second term less than \(1/4\). But \(\log2-1/4>\log(3/2)\),
as \(\int_1^{4/3}dt/t>1/4\). This contradicts
\(2/3<2B/R<3/2\) from \eqref{eq:ratio}.

For infinitude, in \([2^j,2^{j+1})\) every pair of primes has
\[
 X_j=32\cdot2^{38}(j+1)^2\ell\bigl(2^{38}(j+1)^2\bigr)
 \le 32\cdot2^{38}(j+1)^2(39+2j)
 \quad(j\ge3).
\]
Partition the interval into consecutive blocks of
\(\lfloor 2^j/(24X_j)\rfloor\) integers, with a possibly shorter
last block. For sufficiently large \(j\), this block size is at
least \(2^j/(48X_j)\), and every pair in a block satisfies
\eqref{eq:close}. If only finitely many triples met the condition,
there would eventually be at most two primes per block and at
most \(2(48X_j+1)\) primes per interval. The polynomial bound
for \(X_j\) would imply convergence of the sum of reciprocals of
primes. Yet \(\prod_{p\le m}(1-1/p)^{-1}\ge\sum_{i=1}^m1/i\)
by unique factorization, and \(-\log(1-1/p)\le2/p\).
The unbounded harmonic sums thus contradict convergence.
\end{proof}

\section{Lower bounds on lengths and exponents}\label{sec:length}

\begin{theorem}\label{thm:length}
Suppose \(q=P^\alpha T^\beta U^\gamma\) has exactly three distinct
prime divisors, all greater than three, and that \((q,n)\) is
admissible with the labeling in Theorem~\ref{thm:reduction}.
Put \(k=(d^2-1)/(q-1)\). Then
\[
 k>q/32,\qquad a>3\alpha,\qquad b>3\beta,\qquad 2c>3\gamma .
\]
If \(q\ge2^{32}\), then
\[
 a>4\alpha,\qquad b>4\beta,\qquad
 k>q^{3/2}/1024,\qquad d^2>q^{5/2}/2048,\qquad
 n>2+q^{7/2}/4096.
\]
In this range the largest of \(R,2B,d\) exceeds \((2PTU)^3\).
If \(q\ge2^{160}\), then also \(a>5\alpha\) and \(b>5\beta\).
\end{theorem}

\begin{proof}
Set \(A=P^\alpha T^\beta\), \(t=U^\gamma\), and \(D=d^2-1\).
We first show that \(d^2>q^{3/2}/2\). At \(P\), the identity
\(2(E-3)=qD-4R\), together with \(a>\alpha\), gives
\(E\equiv3\pmod P\) and \(D\equiv8\pmod P\).
Multiplying the identity by \((E+3)/2\) gives
\(D-8\equiv24q\pmod{P^{\alpha+1}}\).
At \(T\) use \(2(E+3)=8B-qD\) and multiply by \((E-3)/2\),
giving \(D-8\equiv24q\pmod{T^{\beta+1}}\).
Since \(k+8=(D-8+8q)/(q-1)\) and \(k-1=(d^2-q)/(q-1)\),
\begin{equation}\label{eq:first-val}
 v_P(k+8)=\alpha,\qquad v_T(k+8)=\beta,\qquad v_U(k-1)=\gamma .
\end{equation}
For the last equality use \(c>\gamma\). Thus
\(q\le(k+8)(k-1)<(k+4)^2\). Because \(q\ge385\), this gives
\(k>\sqrt q-4>3\sqrt q/4\), so \(d^2>q^{3/2}/2\).

By \eqref{eq:root-error}, both \(R,B\) exceed \(9qd^2/80\).
Combining with \(d^2>q^{3/2}/2\) gives
\[
 R,B>\frac{9q^{5/2}}{160}>q^2 .
\]
Therefore \(a>2\alpha,\ b>2\beta\). Take \(i\ge2\) with \(a\ge i\alpha\) and \(b\ge i\beta\).
The root identities give
\[
 2E\equiv6+qD\pmod{P^{i\alpha}},\qquad
 2E\equiv-(6+qD)\pmod{T^{i\beta}}.
\]
Square these congruences and combine the coprime moduli to obtain
\begin{equation}\label{eq:quadratic-cong}
 D\equiv 8+3qD+q^2D^2/4\pmod{A^i}.
\end{equation}
Fractions in these congruences use modular inverses.
If also \(2c\ge i\gamma\), then \(D\equiv-1\pmod{t^i}\).
Since \(q\) is a multiple of \(A,t\), iterating
\eqref{eq:quadratic-cong} and dividing by \(q-1\) gives
\begin{equation}\label{eq:cong-k}
 \begin{array}{c|cc}
 i & k\bmod A^i & k\bmod t^i\\ \hline
 2 & -8-32q & 1+q\\
 3 & -8-32q-120q^2 & 1+q+q^2
 \end{array}
\end{equation}
whenever the respective hypotheses hold. Indeed the first successive
values of \(D\) are \(8\), \(8+24q\), and \(8+24q+88q^2\) modulo
\(A,A^2,A^3\), and division uses \((q-1)^{-1}\equiv
-(1+q+\cdots+q^{i-1})\) at the two moduli.

The hypotheses for \(i=2\) hold. Put \(H=(k+8)(k-1)/q\), a positive
integer by \eqref{eq:first-val}. The product
\((k+8+32q)(k-1-q)\) is divisible by \(q^2\). Its terms
of degrees zero and one in \(q\) give the positive integer
\begin{equation}\label{eq:J}
 J=\frac{H+31k-40}{q}.
\end{equation}
Here \(k\ge4\) by \eqref{eq:three-length}. If \(k\le q/32\),
then \(H<(k^2+7k)/q\le k/32+7/32\), and
\(0<H+31k-40<32k\le q\), a contradiction.

It follows that \(d^2>q(q-1)/32\). By \eqref{eq:root-error},
\(R,B>9q^2(q-1)/2560>q^3/300\). Each of \(q/P^\alpha\)
and \(q/T^\beta\) is at least \(35\), so
\(P^{3\alpha},T^{3\beta}\le q^3/35^3\) and \(a>3\alpha,\ b>3\beta\).
If \(t>A\), then \(1+q<t^2\), and \(k\equiv1+q\pmod{t^2}\).
The least positive possibility \(k=1+q\) gives \(d=q\), which
cannot be a power of \(U\). Thus \(k\ge1+q+t^2\) and
\(d^2\ge q^2+(q-1)t^2>t^3\). If \(t\le A\), then
\(q(q-1)/(32t^3)\ge(35/32)(1-1/385)>1\) and again \(d^2>t^3\).
This gives \(2c>3\gamma\). The higher-order bounds on \(k,a,b\)
are proved in Appendix~\ref{app:length}.

Finally \(d^2=1+k(q-1)\) and \(n=2+q^2k/4\) give the two
asserted bounds for \(d^2,n\) when \(q\ge2^{32}\).
Using \(q-1>9q/10\) in \(d^2>k(q-1)\), we have
\[
 R>\frac{9qd^2}{40}>\frac{81q^{7/2}}{409600}
 >\frac{q^{7/2}}{6000}>(2q)^3\ge(2PTU)^3 .
\]
\end{proof}

\section{Counts on coordinate slices}\label{sec:slices}

Let \(J\subseteq[n]\) be a set of prescribed coordinates, with
\(|J|=t\le\min(r,n-s)\). Write \(I=[n]\setminus J\), \(N=n-t\).
For a fixed \(x\in\Sigma^I\), let \(\rho_I\) be Hamming distance on
\(\Sigma^I\) and put
\begin{equation}\label{eq:counts}
 D(z)(y)=\sum_{u\in\Sigma^I} f(u,y)z^{\rho_I(u,x)},\qquad y\in\Sigma^J .
\end{equation}
Here \((u,y)\) denotes the word with restrictions \(u,y\) on \(I,J\).
Write \(G,H\) for the constant and linear tables of \(D\), and
let \(S_i\) for \(i\in J\) sum over replacements in coordinate \(i\)
of a table on \(\Sigma^J\). Set
\begin{align*}
 Q_j(z)&=(1+qz)^{N-j}\quad(0\le j\le N), & L&=N(q-1)-qs,\\
 \mathcal P(z)&=\prod_{i\in J}\bigl(\Id+z(q\Id-S_i)\bigr),\\
 W(z)&=\frac{Q_r(z)-Q_s(z)}{qd},&
 K(z)&=\frac{Q_0(z)-Q_s(z)-qsW(z)}V .
\end{align*}

\begin{theorem}\label{thm:slices}
Suppose \((q,n)\) is admissible. For a perfect code the count
polynomials \eqref{eq:counts} satisfy
\begin{equation}\label{eq:slice}
 (1+z)^ND\left(\frac z{1+z}\right)=
 Q_s\mathcal P G+
 W\bigl(\mathcal P(H-LG)-(1+qz)\mathcal P'G\bigr)+K,
\end{equation}
where \(K\) is added at each entry and \(\mathcal P'\) denotes
differentiation in \(z\). For arbitrary integer tables \(G,H\), the
right side determines an integer polynomial \(D(z)(y)\) of degree
at most \(N\) at each entry, with constant and linear terms \(G,H\).
If \(x\) is the restriction of a codeword \(c_0\) and \(t\le3\), then
\(G(y)=\mathbf 1_{\{y=(c_0)_J\}}\) and \(H=0\).
\end{theorem}

Krotov's formula for a product of perfect colorings already reconstructs
the genuine counts \cite[Theorem~8 and Corollary~2]{krotov}. In this
case one uses the radial coloring around \(x\) on \(I\), the singleton
coloring on \(J\), and the three covering layers of \(C\).
The covering layers form an equitable partition. In fact, at distance
\(i=0,1,2\) from its center, a word has \(i\) neighbors one layer
closer to that center. For \(i<2\), all its neighbors stay within that
center's ball, and the number in the next layer is \((n-i)(q-1)\).
For \(i=2\) any neighbor outside that ball must be at distance two
from its own center, since otherwise that center would also cover the
original word. These facts fix all neighbor counts. On the slice
over \(x\), the three layer tables are \(G\),
\(H+\sum_{i\in J}(S_i-\Id)G\), and their entrywise complement to one.
Equation \eqref{eq:slice} gives a closed expression and extends to
integer input tables independently of whether those tables arise from
a coloring.

\begin{proof}
For \(S\subseteq J\) let \(\pi_S\) be the projector with factors
\(\Id-S_i/q\) at \(i\in S\) and \(S_i/q\) at \(i\in J\setminus S\).
Put \(h=|S|\). After applying \(\pi_S\), the two nonconstant
components of \(f\) have levels \(r-h,s-h\) on \(I\).
Both levels lie between \(0\) and \(N\). The global constant \(1/V\)
survives precisely for \(S=\varnothing\).
On level \(j\) on \(I\) the distance-one sum has eigenvalue
\(N(q-1)-qj\), and the product \(\prod_{i\in I}(\Id+zS_i)\)
has eigenvalue \(Q_j(z)\). Evaluating this product at \((x,y)\) gives
\(\widetilde D(z)(y)=(1+z)^ND(z/(1+z))(y)\), because each
unchanged coordinate contributes \(1+z\) and each changed one
contributes \(z\).

Let \(f_r,f_s\) be the evaluations at \((x,y)\) of the two
projected components of \(f\). Then
\begin{align*}
 f_r+f_s&=\pi_S G-\frac{\mathbf 1_{\{S=\varnothing\}}}{V},\\
 (L+qh+qd)f_r+(L+qh)f_s
 &=\pi_S H-\frac{\mathbf 1_{\{S=\varnothing\}}N(q-1)}{V}.
\end{align*}
Solving for \(f_r\) and using \(Q_{j-h}=(1+qz)^hQ_j\) gives
\[
 \pi_S\widetilde D=(1+qz)^h
 \bigl(Q_s\pi_S G+W\pi_S(H-(L+qh)G)\bigr)
 +\mathbf 1_{\{S=\varnothing\}}K .
\]
The sum of \((1+qz)^h\pi_S\) is \(\mathcal P\), by multiplying
the two complementary projections in each coordinate with the
weight \(1+qz\) on the sum-zero part. Differentiating gives
\(\sum_S qh(1+qz)^h\pi_S=(1+qz)\mathcal P'\).
Summing the last display proves \eqref{eq:slice}.

The operator \(\mathcal P\) and its derivative are integral.
To see that \(W\) is integral, divide it by \(Q_s\). The coefficient
of \(z^j\) for \(1\le j\le d\) is
\[
 \frac{q^{j-1}}{d}\binom dj
 =\frac{q^{j-1}}j\binom{d-1}{j-1}.
\]
By the first expression every denominator prime divides \(d\), hence
\(q\). By the second, for such a prime \(p\) the nonnegative valuation
follows from \(v_p(j)\le j-1\), since \(j\le2^{j-1}\).
For \(K\), divide by \(Q_s\) to get
\[
 \frac{(1+qz)^s-1-\frac{s}{d}((1+qz)^d-1)}{V}.
\]
Its numerator has integer coefficients by the integrality of \(W/Q_s\),
so any denominator prime divides \(V\), hence \(q\). The constant and
linear terms vanish. Using \(2V=q^2rs\), the coefficient of \(z^j\)
for \(2\le j\le s\) is
\[
 \frac{2q^{j-2}}{j!}
 \frac{\prod_{i=1}^{j-1}(s-i)-\prod_{i=1}^{j-1}(d-i)}{s-d}.
\]
The second factor is integral by the difference-of-values identity for
integer polynomials. Also
\(v_p(j!)=\sum_{h\ge1}\lfloor j/p^h\rfloor<j/(p-1)\).
For \(j\ge2\) this gives \(v_2(j!)\le j-1\) and
\(v_p(j!)\le j-2\) for \(p\ge3\). Hence \(2q^{j-2}/j!\) has
nonnegative valuation at every prime dividing \(q\), proving
integrality of \(K\).

The degrees of the two table-dependent terms in \eqref{eq:slice}
are at most \(N-s+t\) and \(N-r+t\). The scalar term has degree at
most \(N\). The inverse substitution is
\(D(z)=(1-z)^N\widetilde D(z/(1-z))\), which preserves integrality
in these degrees. At zero, \(\mathcal P(0)=\Id\), \(W(0)=K(0)=0\),
\(W'(0)=1\), and \(K'(0)=0\). Differentiating \eqref{eq:slice}
gives \(\widetilde D'(0)=NG+H\), proving the assertion about \(G,H\).
Finally, if \(t\le3\) and \(x=(c_0)_I\), any word counted by \(G\)
or \(H\) is within \(t+1\le4\) of \(c_0\). Only \(c_0\) itself
can contribute, because distinct codewords are at distance at least
five.
\end{proof}

\begin{corollary}\label{cor:formal}
Assume only \(V\mid q^n\) and two integer roots \(1\le r<s\le n\).
For \(J=\varnothing\), use the right side of \eqref{eq:slice} with
the three pairs \((G,H)=(1,0),(0,1),(0,0)\) and apply the inverse
substitution. The three resulting formal distance enumerators have
integer coefficients if and only if the prime divisors of \(d\)
all divide \(q\).
\end{corollary}

\begin{proof}
The three input pairs are forced at words in covering layers
\(0,1,2\), respectively. Theorem~\ref{thm:slices} gives sufficiency.
For necessity, the forward substitution preserves integrality since
\(z^j\) becomes \(z^j(1+z)^{n-j}\). The difference of the transformed
polynomials for \((0,1)\) and \((0,0)\) is \(W\), whose coefficient
of \(z^{n-r}\) is \(q^{n-r-1}/d\).
Thus integrality implies \(d\mid q^{n-r-1}\).
\end{proof}

For admissible parameters, any code must also realize nonnegative
counts subject to compatibility across different choices of \(x\)
and \(J\). These constraints concern all slices of a common indicator.
The exact classification for three unrestricted prime bases greater
than three remains open.

\appendix
\section{Exact certificate for pairs of primes}\label{app:certificate}

\subsection{Sharpening the logarithmic bound}

For each pair \(u<v\) in \([5,500]\), start at the integral bound \(X\)
of Theorem~\ref{thm:exclusions}. With \(x=\log d<X\), set
\(H_0=16X^2\), \(N_0=4\ell(H_0)+32\), \(C_0=2^{N_0}\).
We approximate \(C_0\log p\) for \(p=2,u,v\) using integers.
Set \(J_0=N_0+16\) and
\begin{align*}
 S(t)&=\sum_{j=0}^{J_0-1}
       \left\lfloor\frac{2^{J_0+1}t^{2j+1}}{2j+1}\right\rfloor,\\
 L(p)&=\left\lfloor
 \frac{mS(1/3)+S((p-2^m)/(p+2^m))}{2^{16}}
 \right\rfloor,\qquad m=\ell(p)-1 .
\end{align*}
Integration of \(2/(1-t^2)\) shows that
\(\log((1+t)/(1-t))=2\sum_{j\ge0}t^{2j+1}/(2j+1)\).
For \(0\le t\le1/3\), the tail at \(J_0\) is at most
\((3/4)9^{-J_0}<2^{-J_0}\). The \(J_0\) floors and the tail
therefore cost less than \(J_0+1\) in scale \(2^{J_0}\).
Combining the two terms for \(\log p=m\log2+\log(p/2^m)\) costs
less than \((m+1)(J_0+1)\) in that scale. The computation checks
\((m+1)(J_0+1)\le2^{16}\), so the final floor leaves
\(0\le C_0\log p-L(p)<2\).

Start with integer rows \((1,0,L(2)),(0,1,L(u)),(0,0,L(v))\),
checking \(L(v)>0\). Given rows \(b_i\) indexed \(0,1,2\), compute
\(g_i=b_i-\sum_{j<i}\mu_{ij}g_j\) with
\(\mu_{ij}=(b_i\cdot g_j)/(g_j\cdot g_j)\). The following operations
use exact rational arithmetic.
\begin{enumerate}
\item Start at \(i=1\). For \(j=i-1,\ldots,0\), replace \(b_i\)
by \(b_i-\lfloor\mu_{ij}+1/2\rfloor b_j\), updating the
Gram--Schmidt quantities after each replacement.
\item If \(\|g_i\|^2<(3/4-\mu_{i,i-1}^2)\|g_{i-1}\|^2\),
swap the two rows and set \(i=\max(1,i-1)\). Otherwise increment \(i\).
Repeat until \(i=3\), with a cap of \(10000\) passes.
\item Check \(\min_j\|g_j\|^2\ge100H_0^2\).
\end{enumerate}

The operations preserve the integer row span. Every nonzero
vector in that span has norm at least \(\min_j\|g_j\|\).
Indeed, take the largest index \(j\) used in the row combination.
The orthogonal component along \(g_j\) is a nonzero integer multiple
of \(g_j\). If \(e_0,e_1,e_2\) are the coefficients of the linear
form on \(2,u,v\), the lattice vector with first coordinates
\(e_0,e_1\) and last coordinate \(\sum_i e_iL(p_i)\) is nonzero.
Each \(|e_i|\le H_0\), so the last coordinate has absolute value
at least \(\sqrt{98}H_0>9H_0\). The logarithm enclosures give
\(C_0|\Lambda|>9H_0-6H_0>1\).
For \(x\ge N_0\ge32\), we have
\(\log(12x)<x/4\) and \(\log2<3/4\). The first inequality holds
at \(x=32\) since \(e^8>384\), and \(x/4-\log(12x)\) increases
thereafter. The second follows from the exponential series.
Hence \(12xe^{-x}<2^{-N_0}\), contradicting
\eqref{eq:small-form}. The certified step replaces \(X\) by \(N_0\).

For each of the \(4278\) pairs, all three successive steps pass and
the third replacement is \(104\). Since \(\log2>2/3\) by the
positive series at \(t=1/3\), this gives \(d<2^{156}\).

\subsection{Enumerating the quotients}\label{app:quotients}

Set \(D_0=2^{156}\). For each unordered pair \(u<v\) test both
orders \((w,z)=(u,v),(v,u)\) in each row below. The variables
\(R,Y,d\) are the odd root, even root, and gap when available.
Enumerate only positive exponents. For any gap considered, let
\(E=d\) if \(d\equiv1\pmod4\) and \(E=-d\) otherwise.
\[
\begin{array}{c|l|l}
 \text{Roles of }(w,z)&\text{Powers and ranges}&
       \text{Numerator for }q\\ \hline
 (P,T)&R=w^a,\ Y=2z^b,\ R,Y<D_0^4,&2(R+Y)-6\\
 &2R/3<Y<3R/2,\quad 1<d=|Y-R|<D_0&\\
 (P,U)&d=z^c<D_0,\ R=w^a,\quad 2d<R<d^4&4R-6+2E\\
 (T,U)&d=z^c<D_0,\ Y=2w^b,\quad 2d<Y<d^4&4Y-6-2E
\end{array}
\]
Divide the numerator by \(d^2-1\). A quotient passes if it is
an integer \(q\ge5uv\), divisible by \(uv\), with
\(4(q-1)\mid d^2-1\). These tests are necessary by
\eqref{eq:ratio}, \eqref{eq:three-length}, \eqref{eq:three-roots},
and \eqref{eq:root-size}. All ranges can be generated by repeated
multiplication. In the first row the ratio window can contain at most
one even-root power per odd-root power, because successive even-root
powers have ratio \(z\ge5\), while the window has multiplicative width
\(9/4\). The \(13\,262\,725\) quotient evaluations across all pairs
yield zero passing quotients. The third prime may be any prime greater than three.

\section{Auxiliary congruences}\label{app:modular}

The pair certificate can be supplemented by modular tests that use
all or part of a prescribed triple. We give two examples for which
these tests alone suffice.

\begin{proposition}\label{prop:modular}
There is no perfect two-error-correcting code when the set of prime
divisors of \(q\) is \(\{101,193,239\}\) or \(\{101,227,v\}\)
with \(v\) prime and \(v\equiv479\pmod{2842948}\). The progression
contains infinitely many primes.
\end{proposition}

\begin{proof}
For an ordering \(P,T,U\) of the three prime divisors of \(q\), put
\(U^*=(-1)^{(U-1)/2}U\), so \(E=(U^*)^c\). Reducing
\eqref{eq:three-roots} gives the following targets. Fractions
denote modular inverses of the denominators.
\begin{equation}\label{eq:targets}
 \begin{array}{c|cc}
 \text{Modulus}&\multicolumn{2}{c}{\text{Required residues}}\\ \hline
 P & (U^*)^c\equiv3 & T^b\equiv3/2\\
 T & (U^*)^c\equiv-3 & P^a\equiv3\\
 U & P^a\equiv3/2 & T^b\equiv3/4
 \end{array}
\end{equation}
For each row used, enumerate powers of the indicated unit from
exponent zero up to its first return to one. A target reached at
exponent \(j\) yields a class \(j\bmod L\), with \(L\) the cycle
length. Intersect the classes for each of \(a,b,c\) separately
by the Chinese remainder theorem. An unconstrained exponent has
class \(0\bmod1\). For \(\{101,193,239\}\) use all three rows.
In lexicographic order of the six assignments, an empty class in
each assignment is \(a,a,a,b,a,b\), respectively.

For the progression write \(2842948=4\cdot101\cdot227\cdot31\).
Use only the rows for the moduli \(101,227\). The classes are as
follows, with \((j,L)\) denoting \(j\bmod L\) and a dash
denoting an empty class.
\[
 \begin{array}{c|ccc}
 (P,T,U)&a&b&c\\ \hline
 (101,227,v)&(56,113)&(16,25)&(4707,11300)\\
 (101,v,227)&-& (6104,11300)&-\\
 (227,101,v)&-&-&-\\
 (227,v,101)&(16,25)&-&(56,113)\\
 (v,101,227)&-&(29,113)&-\\
 (v,227,101)&(1204,11300)&-&-
 \end{array}
\]
All entries use \(v=479\) as a residue representative. For example,
in the surviving row, powers of \(101,227,-479\) meet the selected
targets with \(a\equiv56\pmod{113}\), \(b\equiv16\pmod{25}\)
and \(c\equiv4707\pmod{11300}\). To test these classes modulo \(31\),
generate the residues for a class \(j\bmod L\) by starting at the
base to the power \(j\) and multiplying by the base to the power
\(L\) until the first return. Starting at zero exponent preserves
the possible residues at positive exponents, because the cycle
can be repeated.
This gives
\[
 \mathcal R=\{1,2,4,8,16\},\qquad
 \mathcal B=\{2,10,19\},\qquad
 \mathcal E=\{12,21,29\}
\]
for \(R,B,E\), respectively. Among the nine pairs from
\(\mathcal B\times\mathcal E\), \(2B-E\) lies in \(\mathcal R\)
only for residues \(B=10,\ E=12\), yielding \(R=8\).
Then \(8B-6-2E\equiv E^2-1\equiv19\pmod{31}\), so
\eqref{eq:three-roots} forces \(q\equiv1\pmod{31}\).
This contradicts \(4(q-1)\mid E^2-1\).
Finally, \(479\) is coprime to the modulus, so Dirichlet's theorem
gives the infinitude assertion.
\end{proof}

For completeness, one can also use \eqref{eq:targets} to reduce
the number of pairs needed for the case in which all three primes
lie in \([5,500]\). For each triple use all three rows and retain
the assignments with three nonempty exponent classes \(A_0,B_0,C_0\).
For a modulus \(m\) coprime to \(PTU\), let \(\mathcal R,\mathcal B,
\mathcal E\) be the residue sets of \(P^a,T^b,(U^*)^c\) from these
classes, computed by the same cycle rule. Let \(\mathcal H\)
be the set of products modulo \(m\) of one residue from each of
the full power cycles of \(P,T,U\). For each
\((b_0,e_0,h_0)\in\mathcal B\times\mathcal E\times\mathcal H\)
check the necessary conditions
\begin{equation}\label{eq:auxiliary}
 2b_0-e_0\bmod m\in\mathcal R,\quad
 8b_0-6-2e_0\equiv h_0(e_0^2-1)\pmod m,\quad
 \gcd(4(h_0-1),m)\mid e_0^2-1.
\end{equation}
The last condition follows from the length divisibility. A
surviving assignment must have a witness at each modulus. Use
all odd primes at most \(199\) outside the triple and also
\(16,32,64\). Among \(129\,766\) triples, \(5753\) have an
assignment after \eqref{eq:targets}, and \(51\) after
\eqref{eq:auxiliary}. Their two smallest primes give \(45\) distinct
pairs, for which Appendix~\ref{app:certificate} gives
\(153\,134\) quotient evaluations with no passing quotient.

\section{Higher-order bounds for the length}\label{app:length}

Continue with the notation of Section~\ref{sec:length}, assuming
\(q\ge2^{32}\). The second row of \eqref{eq:cong-k} gives
\[
 q^3\mid(k+8+32q+120q^2)(k-1-q-q^2).
\]
The coefficients in degrees zero, one, and two in \(q\) are
\((k+8)(k-1),\,31k-40,\,119k-160\). The first two terms sum to
\(Jq^2\) by \eqref{eq:J}. Thus
\begin{equation}\label{eq:third}
 I_0=\frac{J+119k-160}{q}\in\Z,\qquad
 J\equiv1112\pmod A,\qquad J\equiv41\pmod t .
\end{equation}
For the last two congruences substitute \(k\equiv-8\pmod A\)
and \(k\equiv1\pmod t\), which follow from \eqref{eq:cong-k}.

\subsection{Third-order estimate}
Put \(z=k/q\). From \eqref{eq:J} and \(q\ge385\),
\begin{equation}\label{eq:Jbounds}
 31z-40/q<J<z^2+32z.
\end{equation}
If \(J=41\) or \(1112\), then \(0<z<36\).
By \eqref{eq:third}, for \(J=41\) write \(k=1+mq/119\),
and for \(J=1112\) write \(k=-8+mq/119\). In either case
\(m\) is a positive integer less than \(4300\), using \(k\ge4\)
and \(119(36+8/385)<4300\).
Substitute these values in
\[
 (k+8)(k-1)+q(31k-40)-Jq^2=0 .
\]
After multiplication by \(119^2\) the constant term in \(q\)
vanishes, and the linear term has coefficient \(1071(m-119)\)
in the first case and \(-1071(m+3808)\) in the second.
Division by \(q\) and reduction modulo \(q\) show that the
corresponding coefficient is a multiple of \(q\). Both absolute
values are less than \(10^7<q\). In the first case \(m=119\),
giving \(k=1+q\) and \(J=32\) by \eqref{eq:J}, a contradiction.
In the second case \(m+3808\) is positive, also a contradiction.

For all other \(J\), \eqref{eq:third} implies
\(q\le |(41-J)(1112-J)|\le (J+1112)^2\). Thus
\(J\ge\sqrt q-1112>\sqrt q/2\).
If \(z\le q^{1/4}/2\), then \eqref{eq:Jbounds} gives
\(J<\sqrt q/4+16q^{1/4}\le5\sqrt q/16\) since \(q^{1/4}\ge256\).
We obtain
\begin{equation}\label{eq:third-lower}
 k>q^{5/4}/2 .
\end{equation}

\subsection{Fourth-order root congruences}
By \eqref{eq:root-error}, \(R,B>qd^2/10\).
If \(a\le4\alpha\) or \(b\le4\beta\), let \(p=P^\alpha\) or
\(T^\beta\), respectively, for that root. Then by
\eqref{eq:third-lower},
\[
 p^4\ge\min(R,B)>q^{13/4}/40,\qquad
 p^2>100q,\qquad d<\sqrt{10/q}\,p^2<p^2/2 .
\]
For the first estimate use \(d^2>k(q-1)>q^{9/4}/4\).
For the second use \(q^{5/8}/\sqrt{40}>100\).
Let \(\sigma=1\) for \(p=P^\alpha\) and \(\sigma=-1\) for
\(p=T^\beta\). Since \(a>3\alpha\) and \(b>3\beta\), the root
formulas give \(\sigma E\equiv3+qD/2\pmod{p^3}\).
Using \(D\equiv8+24q\pmod{A^2}\), this becomes
\[
 \sigma E\equiv3+4q+12q^2\pmod{p^3}.
\]
Since \(d+3+4q<p^2\), the congruence modulo \(p^2\) forces
\(\sigma E=3+4q\). The congruence modulo \(p^3\) would now
give \(p^3\mid12q^2\), impossible because the base of \(p\)
exceeds three and \(\gcd(p,q/p)=1\).
Therefore \(a>4\alpha\), \(b>4\beta\).

Now \eqref{eq:quadratic-cong} holds modulo \(A^4\), with
\(D\equiv8+24q+88q^2+360q^3\). The last coefficient is
\(3\cdot88+(2\cdot8\cdot24)/4=360\). Dividing by \(q-1\) gives
\(k\equiv-8-32q-120q^2-480q^3\pmod{A^4}\).
In parallel \(D\equiv-1\pmod{U^{\min(4\gamma,2c)}}\), so
\(k\equiv1+q+q^2+q^3\) at that modulus.
Let \(w=U^{\min(\gamma,2c-3\gamma)}\), a positive power.
Then \(q^3Aw\) divides
\[
 (k+8+32q+120q^2+480q^3)(k-1-q-q^2-q^3).
\]
The first three terms in powers of \(q\) sum to \(q^3 I_0\)
by \eqref{eq:J} and \eqref{eq:third}. The coefficient of \(q^3\)
is \(479k-640\), and the later terms are multiples of \(q^4\).
Since \(Aw\mid q\), we get
\begin{equation}\label{eq:fourth}
 I_0\equiv4472\pmod A,\qquad I_0\equiv161\pmod w .
\end{equation}

\subsection{Fourth-order estimate}
Suppose \(k\le q^{3/2}/1024\). Equation \eqref{eq:third-lower}
gives \(I_0\ge119z-160/q>4472\). By \eqref{eq:Jbounds},
\[
 I_0<119z+(z^2+32z)/q<120z
\]
because \(z\le\sqrt q/1024\). Coprimality in \eqref{eq:fourth}
gives
\begin{equation}\label{eq:gap-mod}
 Aw\le (I_0-4472)(I_0-161)<14400k^2/q^2 .
\end{equation}
If \(2c\ge4\gamma\), then \(w=t\), and \eqref{eq:gap-mod} gives
\(k>q^{3/2}/120\). If \(2c<4\gamma\), then
\(w=d^2/t^3\), so \(Aw=qd^2/t^4>q(q-1)k/t^4\). Since
\(14400/(1-1/q)<14401\), we get
\begin{equation}\label{eq:gap-ineq}
 q^4/t^4<14401k .
\end{equation}
Use the second-order congruence at \(t^2\) to define the
integer \(u=(k-1-q)/t^2>0\), where positivity follows from
\eqref{eq:third-lower}. The identity
\[
 d^2=t^2\bigl(A^2+(q-1)u\bigr)
\]
gives \(u<t^2/(q-1)<t\), since \(d^2<t^4\). It also gives
\(u\equiv A^2\pmod t\) because \(d^2\) is divisible by \(t^3\).
Thus \(m=(A^2-u)/t\) is a nonnegative integer. If \(m=0\),
then \(d^2=q^3\), impossible since \(A>1\) is coprime to \(U\).
Hence \(0<m<A^2/t\).
The second-order congruence at \(A^2\) gives
\(t^2u+9+33At\equiv0\pmod{A^2}\). Multiply by \(m^2\) and
substitute \(mt=A^2-u\) to get
\begin{equation}\label{eq:cubic}
 A^2\mid u^3+9m^2-33Amu .
\end{equation}
Using \(u<k/t^2\), \(m<A^2/t\), \(A=q/t\) and
\eqref{eq:gap-ineq}, the three terms divided by \(A^2\)
satisfy
\begin{align*}
 \frac{u^3}{A^2}
 &<\frac{k^3}{q^2t^4}
 <\frac{14401k^4}{q^6}\le\frac{14401}{1024^4},\\
 \frac{9m^2}{A^2}
 &<\frac{9q^2}{t^4}
 <\frac{9\cdot14401k}{q^2}\le\frac{9\cdot14401}{1024\cdot2^{16}},\\
 \frac{33mu}{A}
 &<\frac{33qk}{t^4}
 <\frac{33\cdot14401k^2}{q^3}\le\frac{33\cdot14401}{1024^2}.
\end{align*}
The first two bounds sum to less than one, and the third is
less than one. The multiple in \eqref{eq:cubic} therefore vanishes.
The congruence \(t^2u\equiv-9\pmod A\) gives \(\gcd(u,A)=1\),
so \(mt+u=A^2\) gives \(\gcd(u,m)=1\).
The equality in \eqref{eq:cubic} implies \(m\mid u^3\),
hence \(m=1\) and \(u\mid9\). For \(u=1,3,9\), the value
\((u^3+9)/(33u)\) is less than three, whereas it equals
\(A\ge35\). This completes the proof that \(k>q^{3/2}/1024\).

\subsection{Fifth powers of the root moduli}
If \(q\ge2^{160}\) and \(a\le5\alpha\) or \(b\le5\beta\),
let \(p,\sigma\) be as in the fourth-order root argument.
Then \(p^5\ge\min(R,B)>q^{7/2}/20480\), giving
\[
 p^3>q^{21/10}/20480^{3/5}>128q^2,\qquad
 d<\sqrt{10/q}\,p^{5/2}<p^3/2 .
\]
The middle inequality follows from \(20480<2^{15}\) and
\(q^{1/10}\ge2^{16}\). The last follows from \(qp>40\).
At precision \(p^4\), the root congruence with
\(D\equiv8+24q+88q^2\pmod{A^3}\) gives
\[
 \sigma E\equiv3+4q+12q^2+44q^3\pmod{p^4}.
\]
As \(d+3+4q+12q^2<p^3\), reduction modulo \(p^3\) gives
\(\sigma E=3+4q+12q^2\). The congruence modulo \(p^4\) would
now require \(p\mid44\) because \(\gcd(p,q/p)=1\);
but \(p^3>128q^2\) implies \(p>44\). This proves the last
assertion of Theorem~\ref{thm:length}.

\section*{Data and code availability}
This preprint presents a theoretical mathematical proof; no external empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}